\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.34in,textheight=9.23in,top=.865in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,xcolor,booktabs}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={The Mersenne subsum test at every polynomial depth},
 pdfsubject={Rational targets in Erdős problem 257}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}

\newcommand{\calD}{\mathcal D}
\newcommand{\bits}{\mathcal B}

\newcommand{\wt}{\operatorname{wt}}
\newcommand{\err}{\mathord{?}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\e}{\mathrm e}
\begin{document}
\begin{center}
{\fontsize{18}{22}\selectfont\bfseries The Mersenne subsum test at every polynomial depth\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}

\begin{abstract}
Can an infinite subsum of \(E=\sum_{n\ge1}1/(2^n-1)\) be rational?
We prove that among reduced fractions in \([0,E]\) of denominator at
most \(Q\), the proportion that pass the first
\(\lfloor(\log_2 Q)^B\rfloor\) steps of the greedy subsum test tends
to \(1/E=0.622395\ldots\) for every fixed power \(B>1\). Hong obtained this
limit for powers below \(5/2\). We prove the same limit for almost
every exact denominator and along both sequences \(2(2^D\pm1)\).
Even after prescribing the initial greedy decisions, we find long
runs of consecutive odd numerators that work for both signs at once.
We also certify \(2^{60}\) steps for \(2^{-32}\). Whether the search
for \(2^{-32}\) ever fails remains open.
\end{abstract}

\section{When can we reject a rational?}\label{sec:intro}
Try to make \(2^{-32}\) by adding distinct terms of the series
\[
     E=1+\frac13+\frac17+\frac1{15}+\cdots
       =\sum_{i\ge1}\frac1{2^i-1}=1.60669515\ldots\, .
\]
The first 32 terms are all too large. We must take the next one, since
the sum of all terms after it is too small. We continue greedily, taking
each term if it does not exceed the current remainder. If the remainder ever falls
strictly between a term and the sum of all later terms, taking the term
overshoots and skipping it leaves us short. Since every earlier choice
was forced, this would rule out every representation of \(2^{-32}\).
How long can we go without hitting such a gap?

We will check the first \(2^{60}\) steps (more than \(10^{18}\))
with just 58 inequalities. There is a reason to look so far. Every
finite sum has odd reduced denominator. If the test for \(2^{-32}\) never
fails, the terms it selects will give an infinite rational subsum, answering
Erd\H{o}s problem~257 \cite{Bloom} in the negative. In 1968 Erd\H{o}s
thought a rational subsum likely for some integer base \(t\ge2\)
\cite[p.~222, (2)]{E68}. For base two, Erd\H{o}s and Graham later
suggested that every infinite subsum might be irrational
\cite[p.~62]{EG}. See also \cite[p.~105]{E88} and the history in
\cite[Section~2]{KT}.

Our main question is how much evidence a long run gives for an infinite
expansion. Take a reduced fraction uniformly from those in \([0,E]\)
of even denominator at most \(Q\). Give the test as many steps as any
fixed power of the number of bits in \(Q\). We prove that the probability
of getting that far tends to \(1/E=0.622395\ldots\), however large the
power. The same limit holds if both parities are allowed. Thus even if
every one of the even-denominator targets eventually fails, no polynomial
in the bit length of the denominator bounds the time to rejection.

\subsection{The test and the counting measure}
Write
\[
  w_i=\frac1{2^i-1},\qquad
  T_i=\sum_{h>i} w_h=\sum_{d\ge1}\frac{2^{-di}}{2^d-1},
  \qquad T_0=E .
\]
The formula for \(T_i\) follows by expanding each \(w_h=\sum_{d\ge1}2^{-dh}\).
Comparison term by term gives, for \(i\ge1\),
\begin{equation}\label{eq:tail}
 2^{-i}<T_i=2^{-i}+O(4^{-i}),\qquad
 \tfrac23\,4^{-i}\le w_i-T_i<2\cdot4^{-i}.
\end{equation}
Before step \(i\) the remainder belongs to \([0,T_{i-1}]\).
Skip \(w_i\) if the remainder is at most \(T_i\), take it if the remainder
is at least \(w_i\), and reject otherwise. The endpoints are allowed.
Passing forever is equivalent to being a subsum since \(T_i\to0\).

\newpage
A \emph{prefix} of length \(m\) specifies the first \(m\) decisions to
skip or take. With \(P\) the sum taken, its interval is
\(J_P=[P,P+T_m]\). Write \(K_m\) for the union of these \(2^m\) disjoint
intervals and \(K=\bigcap_m K_m\). Then \(K\) is nowhere dense and
\begin{equation}\label{eq:length}
                    |K|=\lim_{m\to\infty}2^m T_m=1,
\end{equation}
where bars denote Lebesgue measure. This is the strict-tail case of the
classical subsum construction \cite[p.~251]{Kakeya},
with the measure formula credited by Nitecki \cite[Theorem~4]{Nitecki}
to Hornich \cite{Hornich}. For these weights see
Kova\v{c} and Tao \cite[Remark~4.1]{KT}, Cook \cite[Theorem~1.8]{Cook}
and Ringer \cite[Remark~9.11]{Ringer}.

Normalize each count on the real line to give mass one to \([0,1)\).
For reduced fractions of exact denominator \(q\), the measure is
\[
        \mu_q=\frac{1}{\varphi(q)}
             \sum_{\substack{a\in\Z\\(a,q)=1}}\delta_{a/q},
\]
where \(\delta_x\) is unit mass at \(x\) and \(\varphi\) is Euler's totient.
For a family of denominators we give each reduced fraction the same
mass, dividing by the sum of the totients. In particular the two
aggregate counts use either all \(q\le Q\) or all even \(q\le Q\).

\subsection{The main results}
In what follows \(\log\) is natural, \(\log_2\) is binary, and \(D\)
is the bit-length parameter. Fix \(B>1\) and put \(N=\lfloor D^B\rfloor\).
We give an error bound with any fixed exponent \(0<\beta<1\).
For a measure \(\mu\), the estimate to be proved is
\begin{equation}\label{eq:local}
     \mu(K_n\cap J_P)=2^{-m}\big(1+O(2^{-D^\beta})\big)
         \qquad(m\le n\le N).
\end{equation}
It holds simultaneously for every prefix of the indicated length \(m\).
Constants may depend on fixed exponents. We write \(f\ll g\) or \(g\gg f\)
for \(f=O(g)\). A bound \(D^{o(1)}\) means
\(O_\epsilon(D^\epsilon)\) for every \(\epsilon>0\).

\begin{theorem}[Counting rational targets]\label{thm:main}
Take \(D=\log_2 Q\) and \(m=\lfloor D/\log D\rfloor\).
Estimate \eqref{eq:local} holds in the following cases.
\begin{enumerate}
\item For each aggregate count. Here one may also take
      \(m=\lfloor cD\rfloor\) for any fixed \(0<c<1/B\).
\item For \(\mu_q\) for all but at most \(Q^{1-1/B+o(1)}\) integers
      \(q\in[Q/2,Q]\).
\item For \(\mu_{2p}\) for all but at most \(Q^{o(1)}\) primes
      \(p\in[Q/2,Q]\).
\end{enumerate}
\end{theorem}

Summing over the \(2^m\) prefixes gives total mass \(1+O(2^{-D^\beta})\).
For each measure here \([0,E]\) has mass \(E+o(1)\) by elementary
interval counting, as detailed in Section~\ref{sec:fourier}. This gives
the proportion in the introduction. The individual estimates even hold
for every translate of the indicated sets of fractions, with the same
exceptional denominators.

An exceptional set of the size in part~2 could contain every denominator
of the form \(2(2^D-1)\). These arise naturally in binary expansions.
Write a zero after the binary point and then repeat a word of \(D\) bits.
Each bit appears about \(D^{B-1}\) times by depth \(N\). One might expect
that the repetitions make it much easier to detect an impossible target.
In fact we obtain the same estimate at \emph{every} sufficiently large
word length.

\begin{theorem}[Repeating and complemented words]\label{thm:grid}
Let \(D\) be an integer, fix \(\beta<\alpha<1\), and take
\(m=\lfloor D^\alpha\rfloor\) and \(H=\lceil D^\beta\rceil\).
For either \(b=2^D-1\) or \(b=2^D+1\), estimate \eqref{eq:local} holds
uniformly for all translates of \(\mu_q\) whenever
\[
                         b/\gcd(b,q)\le 2^H .
\]
In particular it holds for the exact denominators \(q=2b\).
\end{theorem}

A high proportion of successes need not give a long uninterrupted run.
We can find the same run of odd numerators for both signs, even if
we specify how every search in the run must begin. Let \(\wt(a)\)
count the ones in the binary expansion of \(a\).

\begin{theorem}[Common runs with prescribed decisions]\label{thm:runs}
Fix \(\beta<\alpha<1\). For all sufficiently large integers \(D\),
choose integers \(1\le h_0\le\lceil D^\beta\rceil\) and
\(0\le r\le\lfloor D^\alpha\rfloor\). Prescribe any first \(r\)
greedy decisions. There is a positive odd center \(a<2^{D+2}\) with
\[
        (a,2^{2D}-1)=1,\qquad \wt(a)\le r+h_0D^{o(1)}
\]
such that all the following targets begin with those decisions and
pass through step \(N\).
\begin{equation}\label{eq:run}
       \frac{a+2h}{2(2^D-1)},\quad
       \frac{a+2h}{2(2^D+1)}
       \ \in K_N\qquad (h\in\Z,\ |h|\le 2^{h_0}).
\end{equation}

Write \(a\) in \(D+2\) bits, allowing leading zeros. We can protect
an initial block of at most \(r+h_0D^{o(1)}\) bits and the final one,
and mark at most \(h_0D^{o(1)}\) positions in between. Keep the
protected bits fixed. Among the intervening bits we may change
any number of unmarked bits and up to \(h_0\) marked bits without
losing the prescribed decisions or survival in \eqref{eq:run}.
If the prescription consists only of skips,
including \(r=0\), all these centers can be taken below \(2^D-1\).
\end{theorem}

The coprimality and weight bounds concern the chosen center alone.
Every target still has even reduced denominator. The extra leading
bits are necessary in general. Taking the first term forces both
central fractions to be at least one, so \(a\ge 2(2^D+1)\).
For \(D=16\), take any odd numerator from \(155617\) to \(155935\).
With either denominator \(131070\) or \(131074\) the search begins
by taking \(1\), skipping \(1/3\) and taking \(1/7\). It passes through
step \(256\). We return to this example in Section~\ref{sec:free}.

A separate calculation takes us much further for the opening example.

\begin{proposition}[A finite certificate]\label{prop:finite}
For every integer \(k\ge32\), the target \(2^{-k}\) passes the first \(2^{60}\) decisions.
Moreover, one can fix just \(254\) bits of a word \(w\) of length
\(100003\) so that all \(2^{99749}\) completions give distinct targets
\(0.0\overline w\) in base two that pass this many decisions.
All have even reduced denominator and least eventual binary period \(100003\).
\end{proposition}

\subsection{Earlier work and the argument}
Ringer \cite[Remark~9.11]{Ringer} gave the proportion \(1/E\) by taking
two limits, first sending \(Q\) to infinity at fixed depth and then
letting the depth grow. Counting the \(2^n\) intervals separately
costs \(O(2^n Q^{-1}\log Q)\) in the normalized aggregate count.
Even a quadratic depth in \(\log Q\) is far beyond the useful range
of this estimate.

Hong \cite[Theorem~1]{HongCount} reached \(2<B<5/2\) in a single limit
with relative error \(O(m^{-7})\) for each prefix of length \(m\).
Here \(m=\lfloor D/64\rfloor\) for the aggregate counts and
\(m=\lfloor D/\log D\rfloor\) for almost all denominators twice a prime.
Hong's other
exact-denominator theorem \cite[Theorem~1]{HongExact} works uniformly
for \emph{every} odd \(b\) in \(q=2^{s+1}b\) through
\(\lfloor s^2/(100\log s)\rfloor\) steps for \(s\ge10^6\).
Our theorems leave that uniform question open at higher powers.
For a fixed positive rational \(x\), our earlier result
\cite[Theorem~2]{Fixed} gives survival of \(x/2^s\) through
\(\lfloor s^{1+\delta(x)}\rfloor\) for all sufficiently large \(s\)
and some \(\delta(x)>0\). Theorems~\ref{thm:main}--\ref{thm:runs}
allow the targets to vary. Under a uniform Hardy--Littlewood hypothesis
Hong \cite[Theorem~7 and Corollary~16]{HongUHL} obtains the proportion
\(1/E\) for membership in \(K\) itself.

Our starting point is Hong's calculation of earlier decisions from short
blocks of the target's binary expansion \cite[Sections~2--4]{HongCount}.
The cost comes from branching. One earlier decision can contribute
to the block under inspection, and that decision in turn can depend
on many earlier ones. We allow each calculation to return an undecided
answer. An undecided bit that enters ten places late changes the scaled
reading by at most \(2^{-11}\). In estimating the probability of uncertainty,
successive delays give multiplicative savings. We therefore bound the
\emph{total} delay along a chain of earlier decisions.

This change has two consequences. We can test a whole interval of
steps using just \(D^{o(1)}\) bits at a well-chosen later position
and its dependencies. A definite answer rules out a first failure
anywhere in the interval. We can also choose many such tests using
disjoint bits. A first failure forces every test to be undecided.
This yields the error in \eqref{eq:local}. Repetition presents a further
difficulty. Inside one test, only a position and the earlier calculations
on which it depends need separate bits. Section~\ref{sec:collisions}
uses this distinction to treat every period.

\section{Checking \texorpdfstring{\(2^{60}\)}{2 to the power 60} steps with 58 inequalities}\label{sec:finite}

The first example illustrates how a single observation can rule out a
whole range of first failures. We use the reading of a failure from
\cite[Section~2]{Fixed} in the following form due to Hong
\cite[Lemma~1]{HongSelected}. For \(s>m\) put
\[
 d_m(s)=\#\{i:i\mid s,\ m<i<s\},\qquad
 C_m(y)=\sum_{j\ge1}2^{-j}d_m(y+j).
\]
Write \(\langle t\rangle\) for the representative of \(t\bmod 1\) in
\((0,1]\). In particular \(\langle0\rangle=1\).

\begin{lemma}[Hong]\label{lem:hong}
Suppose \(x\) has passed through \(m\) with prefix sum \(P\). If its
first failure is at \(n>m\), then
\[
        \langle 2^y(x-P)\rangle<C_m(y)\qquad(n\le y<2n).
\]
\end{lemma}

\begin{proof}
At the failure take \(w_n\) anyway, and take nothing later. This gives
a sum \(x+e\) with
\begin{equation}\label{eq:excess}
                 0<e<w_n-T_n<w_n-2^{-n}.
\end{equation}
Expand the terms selected after \(m\) as binary series. Multiplication
by \(2^y\) makes all contributions through place \(y\) integral. The
rest have total \(R\le C_m(y)\), since an index contributing at \(y+j\)
divides \(y+j\) and is at most \(n\le y\).
The contributions at \(2n,3n,\ldots\) alone give
\(R\ge 2^y(w_n-2^{-n})>2^ye\). Hence \(R-2^ye\) is a strictly
positive representative of \(2^y(x-P)\) modulo one. The least such
representative is at most \(R-2^ye<C_m(y)\).
\end{proof}

\subsection{The first check by hand}

Take \(m=32\). For any \(0<x\le2^{-32}\) the first 32 decisions are
skips. A failure between steps 33 and 54 would give
\(\langle 2^{54}x\rangle<C_{32}(54)\).
None of \(55,\ldots,60\) has a proper divisor exceeding 32.
For later terms we use the simple bound
\begin{equation}\label{eq:tailcert}
  2^J C_m(y)
   \le \sum_{j=1}^J 2^{J-j}d_m(y+j)
          +2\big(\lfloor\sqrt{y+J}\rfloor+3\big).
\end{equation}
Indeed, \(d_m(v)\le2\sqrt v\), and for \(h\ge1\) we have
\(\sqrt{y+J+h}\le\lfloor\sqrt{y+J}\rfloor+1+h\).
Sum with weights \(2^{-h}\). Thus \(C_{32}(54)\le20/64<1/2\).
If bit 55 of \(x\) is one, then \(\langle2^{54}x\rangle\ge1/2\).
This eliminates all 22 possible failure steps. The same conclusion
holds for \(x=2^{-32}\), since the representative is then 1.

\subsection{The remaining checks}

\begin{proof}[Proof of Proposition~\ref{prop:finite}]
Each row of the certificate gives positive integers \(y,r,J\) for
which the right side of \eqref{eq:tailcert} is at most
\(2^J-2^{J-r}\), with \(m=32\). Thus it suffices to put ones in
positions \(y+1,\ldots,y+r\) of \(x\). The first rows have
\((y,r)=(54,1),(108,1),(216,2),(420,3)\).
Starting at \(u=32\), every successive \(y\) satisfies
\[
                       u<y\le2u+1.
\]
It therefore covers every possible first failure in \((u,y]\), after
which we replace \(u\) by \(y\). The last value is
\(1\,355\,712\,646\,745\,076\,480>2^{60}\).

For \(x=2^{-k}\), \(k\ge32\), the first \(k\) decisions are skips.
If a later step \(n\) were the first failure in the covered range,
its row would have \(y\ge n>k\), whence \(\langle2^yx\rangle=1\).
This contradicts Lemma~\ref{lem:hong} with \(m=32\).

For \(x=0.0\overline w\), put zeros in the first 31 positions of \(w\)
and a one in its last position. This gives \(0<x<2^{-32}\).
Place \(y+j\) of \(x\) reads position \(1+((y+j-2)\bmod 100003)\)
of \(w\). The 58 rows require 222 ones at distinct positions, all
disjoint from the 32 positions already fixed. This leaves \(99749\)
bits free. The word is nonconstant and its length is prime, so its
least period is \(100003\). If \(a\) is its integer value, the target is
\(a/(2(2^{100003}-1))\) with \(a\) odd. This also proves distinctness
and the assertion about reduced denominators.

The integer checks in the verification archive establish the numerical
claims about the rows. The checker verifies all 1353 factorizations
of \(y+j\), lists the divisors, and checks the scaled inequality and
the coverage. For primes \(p\ge1000\) it uses 2627 recursive certificates
of the type introduced by Pratt \cite{Pratt}, as described in
\cite[pp.~1--2]{WN}. Each supplies a proved factorization of \(p-1\)
and an integer \(g\) satisfying
\[
       g^{p-1}\equiv1\pmod p,\qquad
       g^{(p-1)/l}\not\equiv1\pmod p
               \quad\text{for every prime }l\mid p-1.
\]
The order is therefore \(p-1\), forcing all nonzero residues to be
units. The recursion starts with trial division below 1000.
\end{proof}

The search for large \(y\) favored values for which
\((y+j)/j\) is prime for \(1\le j\le 4\) or \(5\).
Small early divisor counts matter most because each successive weight
halves. The certificate needs no assertion that such patterns recur.
Hong \cite[Theorem~5]{HongSelected} treats the different target \(1/2\)
through \(2^{54}+80\) steps by determining which divisors contribute.
Our example uses his bound with \emph{all} eligible divisors.

\section{A test that can leave earlier decisions open}\label{sec:test}

To count many rational targets at once we need observations whose
outcomes are predictable in distribution. A bound on all divisors can
lose the information that many corresponding terms were skipped.
We will keep as much of that information as we can recover cheaply.

Set
\[
     X=2N,\qquad L=\lceil102\log_2 X\rceil,\qquad
     20L\le m\le N,\qquad I_P=[P,P+2^{-m}).
\]
The inner interval \(I_P\) differs from \(J_P\) by length \(O(4^{-m})\).
If \(x\) is uniform in \(I_P\), the fractional part of \(2^m x\)
is uniform in \([0,1)\). All binary digits after position \(m\) are
therefore independent fair bits, even when \(P\) is not dyadic.

\subsection{What one reading can tell us}

Let \(f_i\) denote a decision, with \(1\) meaning take. Its term writes
a copy of \(f_i\) at each of \(i,2i,3i,\ldots\) in the binary sum
before carrying. This is the divisor expansion of a Lambert series
used by Erd\H{o}s \cite[pp.~63--64]{E48}, \cite[p.~222, (1)]{E68}.
To read position \(v\), multiply
by \(2^{v-1}\) and work modulo one. The primary contributions from
\(v\) onwards give
\begin{equation}\label{eq:primary}
        A_v=\sum_{i\ge v}2^{v-1-i}f_i
           \ \in\ [f_v/2,(f_v+1)/2].
\end{equation}
To identify the half containing \(A_v\) we need to subtract the extra
copies from earlier decisions. For instance, if \(v=2i-3\), a copy
of \(f_i\) at \(2i\) contributes \(1/16\). If \(f_i\) is unknown,
an error allowance of \(1/16\) covers either answer. If we try to
determine \(f_i\), a copy five places late in that calculation
has undergone a total delay of eight places along this chain.
We charge those eight places to a single allowance \(L\).

We group possible first failures \(m<n\le N\) into bands
\begin{equation}\label{eq:band}
        t\le n<1.1t,\qquad t=m(1.1)^a,\quad a=0,1,\ldots,\quad t\le N.
\end{equation}
For each band we will choose one or more integers \(y\in[1.25t,1.4t]\).
If the first failure is at \(n\) in this band, append a one at \(n\)
and zeros afterwards as in Lemma~\ref{lem:hong}. Now \(A_y=0\), and
the error from the excess in \eqref{eq:excess} is still tiny even after
multiplication by \(2^{y-1}\). Thus the same \(y\) can test a whole
band. It need only tell us whether zero is possible.

\subsection{The calculation}

Write \(x\equiv z+\theta\pmod1\). Normally \(z\) is the fractional part
of \(x\) and \(\theta=0\). On a translated grid we read bits of the
untranslated \(z\) and add the phase from \(\theta\) exactly. This
avoids having to follow carries in the addition of \(\theta\).

A state \((v,s)\), where \(m<v\le X\) and \(0\le s\le L\), returns
\(0,1\) or \(\err\). The last symbol means undecided. Start at
\((y,L)\). At \((v,s)\) use all children
\begin{equation}\label{eq:edge}
       (i,s-j),\qquad i=(v+j)/d>m,\quad d\ge2,\quad 0\le j\le s,
\end{equation}
where \(d,j,i\) are integers. Such an edge represents the copy at
\(di=v+j\). We have \(i\le(v+L)/2<v\), so the procedure terminates.
The positions inspected are independent of the answers.

Let \(U_v=2^{-L}\lfloor2^L\{2^{v-1}z\}\rfloor\), the block of \(L\)
bits starting at \(v\), read as a fraction. Use the terminating
expansion at dyadic points. Form
\begin{equation}\label{eq:state}
 \begin{split}
 Z_v&=U_v+2^{v-1}(\theta-P)
                 -\sum_{\text{children returning }1}2^{-1-j},\\
 R_v&=8X2^{-s}+\sum_{\text{children returning }\err}2^{-1-j}.
 \end{split}
\end{equation}
Here \(Z_v,R_v\) depend on \(s\) as well. Return \(\err\) if the
closed interval \([Z_v-R_v,Z_v+R_v]\) meets \(\tfrac12\Z\).
Otherwise its image modulo one lies in one open half. Return \(0\)
in the lower half and \(1\) in the upper half.

\begin{lemma}[Detection]\label{lem:detect}
If \(x\in I_P\) first fails in the band \eqref{eq:band}, every test
\((y,L)\) for that band returns \(\err\).
\end{lemma}
\begin{proof}
Use the overshooting word \(f\) above. We show by induction in \(v\)
that the interval in \eqref{eq:state} contains \(A_v\) up to an integer
translate. Every definite answer then agrees with \(f_v\).

Expand \(2^{v-1}(x+e-P)\). All copies before \(v\) are integral.
The primary copies give \eqref{eq:primary}, and those at \(di=v+j\)
with \(d\ge2,\ 0\le j\le s\) are covered by the children by induction.
There are at most \(v+j\) copies at any one offset. Even counting
the last included offset again, the total allowance needed for omitted
copies, input truncation and the excess is at most
\[
    \sum_{j\ge s}(v+j)2^{-1-j}+2^{-L}+2^{y-2n}
    =(v+s+1)2^{-s}+2^{-L}+2^{y-2n}<8X2^{-s}.
\]
Here \(v\le y\le1.4n\) and \(n>m\ge20L\).
This proves the containment. At \(y>n\), the interval must meet an
integer since \(A_y=0\).
\end{proof}

\subsection{The probability of an undecided answer}

Along a path of \(r\) edges let \(J\) be the sum of its offsets \(j\).
All paths from \((y,L)\) have \(J\le L\). Count different paths
separately, even if they end at the same state, and put
\[
                       W_y=\sum_{\rm paths}2^{r-J/2}.
\]
The empty path contributes one.
\begin{lemma}[Fresh bits]\label{lem:fresh}
Suppose each block \(U_v\) in a test is uniform on its \(2^L\)-point
grid and independent of the joint collection of blocks strictly below it
along its paths. For fixed \(\theta,P\) the probability of \(\err\)
at \((y,L)\) is at most \(50X2^{-L/2}W_y\).
\end{lemma}

\begin{proof}
Write \(p(v,s)\) for the probability of \(\err\).
Given the descendant blocks, the radius \(R_v\) and the translation
of \(U_v\) are fixed. Two arcs of radius \(R_v\) about the half-integer
boundaries catch at most a proportion \(4R_v+4\cdot2^{-L}\) of the
grid. Taking expectations gives
\begin{equation}\label{eq:rec}
        p(v,s)\le 50X2^{-s}
             +2\sum_{\text{children}}2^{-j}p(i,s-j).
\end{equation}
There is no independence assumption among the children. On iteration,
the first term at the end of a path costs
\[
  50X\,2^{r-J}2^{-(L-J)}
       \le 50X\,2^{-L/2}2^{r-J/2}.
\]
The inequality spends half the precision to pay for the number of
paths, retaining a discount for every delay. Summation proves the lemma.
\end{proof}

For a continuous uniform input in \(I_P\) with \(\theta=0\) the
hypothesis holds since \((v+L)/2+L<v\), so the descendant blocks end
before position \(v\). We have conditioned only on the initial interval.
Conditioning on survival to \(v\) could already reveal bits of \(U_v\).

\section{How many different positions does one test read?}\label{sec:path}

We need two counts. A modest polynomial bound on \(W_y\) suffices in
Lemma~\ref{lem:fresh}. To count rational inputs we will specify each
bit used by a test. That requires a much stronger bound on the number
of \emph{distinct} positions read. The same position can be reached
by many paths.

Let \(\calD(y)\) be the set of sites reachable from \((y,L)\),
including \(y\), ignoring the remaining allowance on arrival. If a
path has successive multipliers \(d_i\) and offsets \(j_i\), set
\(a_0=1\), \(a_i=d_1\cdots d_i\). At the end of the path, with
\(a=a_r\), the site \(v\) satisfies
\begin{equation}\label{eq:shift}
           av=y+\sum_{i=1}^r a_{i-1}j_i,\qquad
           v=y/a+u,\quad 0\le u\le L.
\end{equation}
Write \(u_i\) for the displacement after \(i\) steps. We have \(u_0=0\)
and \(u_i=(u_{i-1}+j_i)/d_i\). Since \(d_i\ge2\),
\[
   2\sum_{i=1}^r u_i\le\sum_{i=0}^{r-1}u_i+J,\qquad
   \sum_{i=1}^r u_i+u_r\le J\le L .
\]
Thus the same allowance \(L\) bounds the sum of the displacements
seen along the path. Also \(a\le y/(m-L)\).

\begin{lemma}[Counting paths]\label{lem:weight}
For \(y\) uniform on the integers of \([1.25t,1.4t]\) in
\eqref{eq:band}, we have \(\mathbb E W_y=O(X^6)\).
\end{lemma}
\begin{proof}
A specified ordered path can start in only one class modulo \(a\)
by \eqref{eq:shift}. For a feasible path \(a\le1.4t/(m-L)\),
so this costs probability \(O(1/a)\). Insert the factor
\((X/a)^6\ge1\) and sum over unrestricted lists of edges to obtain
\[
  \mathbb E W_y\ll X^6\sum_{r\ge0}
       \left(2\sum_{j\ge0}2^{-j/2}\sum_{d\ge2}d^{-7}\right)^r .
\]
The ratio is below one by comparison of the last sum with
\(2^{-7}+\int_2^\infty u^{-7}\,du\).
\end{proof}

\subsection{Remembering only some of the divisions}

A product \(a\) gives at most \(L+1\) possible endpoints by
\eqref{eq:shift}. Hong \cite[Lemma~3]{HongCount} bounds the number of
possible products from an individual starting point. We can choose the
starting point. Our aim is to show that, on average, the number of
products grows more slowly than every positive power of \(X\).

For example, suppose a path divides successively by \(2,3,101\).
After the first two divisions the site is \(\lfloor y/6\rfloor\)
plus a small nonnegative integer. To perform the last division, we
need \(\lfloor y/6\rfloor\) to have a particular residue modulo \(101\),
once that correction and the last offset are known. We could have
forgotten the order of the first two divisions. If there are several
large multipliers, the total delay bounds how much information about
the corrections we need to retain.

\begin{lemma}[Residue classes for products]\label{lem:records}
There is a collection of pairs \((a,S)\), with \(a\le X\) a positive
integer and \(S\subseteq\Z/a\Z\), such that every path starting at
any \(m<y\le X\) has a pair with its product \(a\) and \(y\bmod a\in S\).
Writing \(\rho=|S|/a\) for the density of a pair, we can arrange
\begin{equation}\label{eq:sumrho}
                         \sum_{(a,S)}\rho\le X^{o(1)} .
\end{equation}
\end{lemma}

\begin{proof}
Fix \(0<\eta<1\). We first give a collection with sum
\(O_\eta(X^{5\eta}\log X)\). For each \(X\) the minimum over all
collections is attained, so taking \(\eta\) arbitrarily small suffices.

We want the tail over large multipliers to be small compared with
the cost of recording a run of small ones. Leaving a middle range
lets us set the upper threshold after that cost is known.
Choose more than \(1/\eta\) disjoint ranges \((Y,Z]\) of multipliers,
starting at \(Y=2\) and taking each \(Z\) sufficiently large after
\(Y\) is fixed. All endpoints are independent of \(X\).
For any path at least one of these ranges contributes a product
at most \(X^\eta\), since the whole product is at most \(X\).
Use this range for the path.

Keep in order the \(k\) large multipliers \(b_1,\ldots,b_k>Z\).
In each of the \(k+1\) intervening or end runs keep just two products,
one of the multipliers at most \(Y\), the other of those in \((Y,Z]\).
Use 1 for an empty product. These data determine \(a\) and the product
\(A_i\) preceding each \(b_i\). At the corresponding step from
\(v_i\), with offset \(j\), record
\[
    t_i=v_i-\lfloor y/A_i\rfloor+j,\qquad
    \lfloor y/A_i\rfloor\equiv-t_i\pmod {b_i}.
\]
Each \(t_i\) is the incoming displacement plus the offset \(j\)
and less than one from rounding. The displacements at these steps
sum to at most \(L\) by \eqref{eq:shift} and the bound that follows it.
The offsets also sum to at most \(L\), so \(\sum_i t_i\le2L+k\).
Let \(S\) consist of all residues satisfying these congruences.

In a complete residue system modulo \(a\), successive division by
the first run product, \(b_1\), the next run product, \(b_2\), and
so on gives independent uniform remainders. Indeed the successive
remainders reconstruct the original residue uniquely in reverse order.
The congruences specify precisely the remainders at the large steps.
Consequently \(\rho=1/(b_1\cdots b_k)\), even with repeated factors.

There are at most \(\binom{2L+2k}{k}\) lists of corrections. This
is at most \(X^\eta\) for \(Z\) sufficiently large. To see this, write
\(L\le C\log X\), \(u=k/\log X\le1/\log Z\). For \(k>0\) the logarithm
of the binomial divided by \(\log X\) is at most
\(u\log(\e(2C+2u)/u)\), which tends to zero with \(u\).
This saving uses the total delay bound. Allowing each correction to
cost \(O(L)\) independently would give a much larger count.

Let \(V\) be the combined product in \((Y,Z]\). In the sum of densities
multiply each term by
\((X/a)^\eta(X^\eta/V)^2\ge1\). Dropping the product restrictions
now gives, for fixed \(k\) and range, the upper bound
\begin{equation}\label{eq:weightrecords}
 X^{4\eta}
 \left(\sum_{b>Z}b^{-1-\eta}\right)^k
 \left(\zeta(2)\prod_{p\le Y,\ p\ {\rm prime}}
                          (1-p^{-\eta})^{-1}\right)^{k+1}.
\end{equation}
Here the first power of \(X^\eta\) pays for the corrections, and the
other three come from the inserted factors. Each medium product is
summed with weight at most its inverse square. Each small product
has only primes at most \(Y\), giving the finite Euler product.
The last parenthesis depends only on \(Y,\eta\). Choose \(Z\) large
enough that the middle sum is at most one and that raising the last
parenthesis to \(k\le\log X/\log Z\) costs at most \(X^\eta\).
Summing over \(k\) and the fixed ranges proves the claim.
\end{proof}

We will use two consequences in both directions along the paths.
For \(U\le y<2U\), restricted to \(m<y\le X\), we have
\begin{equation}\label{eq:meanD}
                \sum_y|\calD(y)|\le U X^{o(1)} .
\end{equation}
Indeed for each feasible pair \(a\le2U/(m-L)\), so \(O(U\rho)\)
starts are possible and at most \(L+1\) sites per start and pair.
Conversely, for a fixed endpoint \(v\) and pair \((a,S)\), the number
of possible starts is at most
\begin{equation}\label{eq:inverse}
                             (L+1)a\rho .
\end{equation}
There are at most \(L+1\) choices of \(\lfloor y/a\rfloor\) between
\(v-L\) and \(v\), and \(a\rho\) choices of the remainder.

\section{Many tests using disjoint bits}\label{sec:packing}

For now the bits of \(z\) have different addresses at all positions.
Later we will use a single word of length \(D\) again and again, so
positions congruent modulo \(D\) will have the same address. Some
occurrences may be complemented. In either convention let \(\bits_y\)
be the set of addresses used by the blocks starting at
\(v\in\calD(y)\).

Call a test \emph{separated} if it uses no address in the first \(m\)
positions, each block reads \(L\) distinct addresses, and the addresses
within any block are disjoint from those of all its strict descendants.
The first convention always gives separation. In the second we require
\(D\) integral and \(m\le D^\alpha\) for fixed \(\alpha<1\).
Section~\ref{sec:collisions} will show that in this case too almost
every candidate in each band is separated.

\begin{lemma}\label{lem:pack}
Suppose at least half the candidates \(y\in[1.25t,1.4t]\) are
separated. One can choose at least \(mD^{-o(1)}\) of them with pairwise
disjoint \(\bits_y\), each satisfying
\[
               |\bits_y|\le D^{o(1)},\qquad W_y\ll X^6 .
\]
For independent fair bits at the addresses after \(m\), any fixed
phase and prefix, and either choice of fixed complements, each chosen
test returns \(\err\) with probability at most \(X^{-40}\).
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:weight}, \eqref{eq:meanD} and Markov's inequality,
we can impose both size bounds and still have \(\gg t\) candidates.
Here \(|\bits_y|\le L|\calD(y)|\) and \(X^{o(1)}=D^{o(1)}\).

How many candidates read a particular address? For one pair
\((a,S)\) a site using it must lie in
\([1.25t/a,1.4t/a+L]\), with \(a\le1.4t/(m-L)\).
In the repeating case the site is in one of \(L\) residue classes
modulo \(D\). Hence there are \(O(L(1+t/(aD)))\) possible sites.
For distinct addresses the simpler bound \(L\) suffices.
By \eqref{eq:inverse} the number of starts reading that address is
at most
\begin{equation}\label{eq:load}
   O\left(L(L+1)\sum_{a\le1.4t/(m-L)}\ \sum_{S:(a,S)}
                           \rho(a+t/D)\right)
                  \le (t/m)D^{o(1)}
\end{equation}
in the repeating case, using \eqref{eq:sumrho} and \(m\le D\).
Drop \(t/D\) for distinct addresses. After selecting a test,
discard all candidates using any of its addresses. This removes at
most \((t/m)D^{o(1)}\) at each selection, proving the number claimed.
Finally separation allows Lemma~\ref{lem:fresh}, and
\(50X2^{-L/2}W_y\ll X^{-44}\).
\end{proof}

For the remainder put \(H=\lceil D^\beta\rceil\).
In both counting theorems \(m/H\) exceeds a fixed positive power of
\(D\) for large \(D\). Thus we can use \(10H\) disjoint tests in each
band. We need no disjointness between different bands. All choices of
addresses are independent of \(P,\theta\).

With distinct addresses, take \(x\) uniform in \(I_P\) and \(z=\{x\}\).
The event that some band has all its chosen tests undecided has
conditional probability at most
\begin{equation}\label{eq:rare}
                  O(\log X)X^{-400H}\le X^{-100H}.
\end{equation}
It contains every failure by \(N\), by Lemma~\ref{lem:detect}.
Later we pay for every assignment of the inspected bits, so even
a small fixed power of the depth could be too many bits.
For a given prefix the event is determined by at most
\begin{equation}\label{eq:positions}
               s\le HD^{o(1)}=D^{\beta+o(1)}
\end{equation}
binary positions. With just one test per band the corresponding cost
is \(D^{o(1)}\) bits and the error is \(O(X^{-40}\log X)\).
This is the saving that permits arbitrary fixed \(B\).

\section{From binary digits to rational denominators}\label{sec:fourier}

The event just constructed can depend on bits far beyond the length
of a denominator. For example, with denominator \(2^D-1\), the bits
at positions \(v\) and \(v+D\) agree. On a general grid of denominator
\(q\), it is the divisibility of a frequency by \(q\) that can make
such a correlation visible. We use Hong's Fourier comparison
\cite[Lemmas~4--6]{HongCount} to count the denominators for which
this can matter. We keep the discrepancy for each full grid until the
last step. This gives the exceptional set for general exact denominators.

\subsection{One calculation for all prefixes and translates}

Write \(\lambda_{q,\theta}\) for the measure giving mass \(1/q\)
to each point of \(\theta+q^{-1}\Z\). On the circle its integral
of \(\exp(2\pi i u x)\) vanishes unless \(q\mid u\), when it has
modulus one. In this section the tests always read the bits of \(x\)
itself. The shift \(\theta\) enters only in the measure.

\begin{lemma}\label{lem:transfer}
For \(m\) as in Theorem~\ref{thm:main} there are nonnegative
\(\Delta_q\), independent of \(P,\theta\), such that
\begin{align}
 \lambda_{q,\theta}(I_P\setminus K_N)
       &\le 2^{-m}X^{-100H}+\Delta_q, \label{eq:Delta}\\
 \sum_{q\le2Q}\Delta_q&\le Q^{1-1/B+o(1)},\qquad
 \sum_{\substack{Q/2\le p\le Q\\p\ {\rm prime}}}\Delta_{2p}
       \le Q^{o(1)}. \label{eq:Dsum}
\end{align}
\end{lemma}
\begin{proof}
Specifying the \(s\) bits in \eqref{eq:positions} and requiring
\(x\in I_P\) gives an intersection of circle conditions
\[
                  \{2^{h_i}x\}\in J_i,\qquad 0\le i\le s .
\]
Here \(h_0=0\), \(J_0\) is \(I_P\) projected injectively modulo one,
and the other \(J_i\) are half-circles specifying one bit at position
\(h_i+1\). The exponents, at most \(X+L\), are the same for every
prefix. At most \(2^s\) disjoint intersections describe the event in
\eqref{eq:rare} restricted to \(I_P\).

For a pointwise upper bound enlarge each arc at both ends by \(1/Q\),
using the whole circle if necessary, and convolve its indicator with
the Fej\'er kernel
\[
      F_T(u)=\frac1T\left|\sum_{j=0}^{T-1}\exp(2\pi iju)\right|^2,
                  \qquad T=\lceil Q^2\rceil .
\]
This kernel has integral one, and mass \(O(1/Q)\) at distance at least
\(1/Q\) from the integers, by the geometric sum formula.
For one intersection \(A\), let \(G\) be the product of the smoothed
factors. Each is in \([0,1]\) and loses at most \(O(1/Q)\) on its arc.
Thus
\[
        \ind_A\le G+C(s+1)/Q,\qquad
        \int_0^1 G(x)\,dx=|A|+O((s+1)/Q).
\]
For the integral, the enlargement and the loss inside the arc give
\(L^1\) error \(O(1/Q)\) per factor. The maps \(x\mapsto 2^{h_i}x\)
preserve Lebesgue measure on the circle, so we can telescope the product.

The coefficient of a smoothed arc at frequency \(k\) is bounded by
\(c(k)=2/(1+|k|)\) for \(|k|<T\), and vanishes otherwise.
For \(\boldsymbol k=(k_0,\ldots,k_s)\) in these ranges put
\[
             u(\boldsymbol k)=\sum_i k_i2^{h_i},\qquad
             c(\boldsymbol k)=\prod_i c(k_i).
\]
On subtracting the Lebesgue integral, all tuples of total frequency
\(u(\boldsymbol k)=0\) cancel. For tuples sharing a nonzero frequency
we use the triangle inequality. Thus \eqref{eq:Delta} holds with
\[
 \Delta_q=2^s\left(\frac{C(s+1)}Q+
  \sum_{\substack{\boldsymbol k:\ u(\boldsymbol k)\ne0\\
                                q\mid u(\boldsymbol k)}} c(\boldsymbol k)\right)
\]
for an absolute \(C\). Neither an arc endpoint nor a grid translation
occurs in this bound. Also
\(2^s\sum_{\boldsymbol k}c(\boldsymbol k)
\le 2^s(O(\log Q))^{s+1}=Q^{o(1)}\), since \(\beta<1\).

Every nonzero frequency here satisfies \(\log(2+|u|)=O(D^B)\).
For \(0<\sigma<1/B\),
\[
  \#\{q\le2Q:q\mid u\}
     \le (2Q)^{1-\sigma}\prod_{p\mid u}(1-p^{-(1-\sigma)})^{-1}
     \le Q^{1-\sigma+o(1)}.
\]
The first inequality weights \(q\) by \((2Q/q)^{1-\sigma}\).
For the second, replace the \(O(D^B)\) distinct primes in increasing
order by consecutive integers from 2. The logarithm of the product
is \(O_\sigma(D^{B\sigma})=o(D)\). Letting \(\sigma\) approach \(1/B\)
gives the first sum in \eqref{eq:Dsum}. For the second sum each
\(u\ne0\) has only \(O(D^B)\) possible prime divisors, which suffices.
\end{proof}

\subsection{Reduced fractions}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For an interval \(J\) of length at most two and any translate, inclusion
and exclusion give an unnormalized count of reduced fractions
\[
          |J|\varphi(q)+O(\tau(q)),
\]
where \(\tau(q)\) counts the divisors of \(q\). This includes either
endpoint convention. We use
\(\tau(q)\le2\sqrt q\) and \(q/\varphi(q)\le1+\log_2 q\).
For the latter, the \(i\)-th smallest prime divisor is at least \(i+1\),
so the product of \(p/(p-1)\) telescopes after this replacement.
In the aggregate, the normalizing sum of totients is \(\gg Q^2\)
in either convention. Indeed, summing
\(\varphi(q)=q\sum_{d\mid q}\mu(d)/d\), with \(\mu(d)\) the
M\"obius function, gives \(Q^2/(2\zeta(2))+O(Q\log Q)\) for all
denominators, and \(\varphi(2q)\ge\varphi(q)\).
Since \(\sum_{q\le Q}\tau(q)=O(Q\log Q)\), the aggregate interval
error after normalization is \(O(Q^{-1}\log Q)\).

In \(I_P\) we can bound failures among reduced fractions from above
by counting all numerators. Multiply \eqref{eq:Delta} by \(q\),
sum and normalize. In either aggregate this gives
\[
            O(2^{-m}X^{-100H})+Q^{-1/B+o(1)}
                  =O(2^{-m-H}).
\]
This explains the range \(c<1/B\) for a linear prefix.

For exact denominators take \(m=\lfloor D/\log D\rfloor\).
Discard \(q\) with \(\Delta_q>2^{-m-4H}\). Since
\(2^{m+4H}=Q^{o(1)}\), \eqref{eq:Dsum} gives both exceptional-set
bounds. At any remaining denominator in the stated ranges, passing
from the full grid to the reduced residues costs a factor of at most
\(q/\varphi(q)=O(D)\) in the failure bound. Thus the normalized
failure mass is again \(O(2^{-m-H})\). The normalized interval error
is \(O(D/\sqrt Q)=o(2^{-m-H})\).

In all cases count \(I_P\) and subtract its failures for the lower
bound. For the upper bound count \(J_P\), whose excess length is
\(O(4^{-m})=o(2^{-m-H})\). The bounds hold at every intermediate
depth by nesting.
\end{proof}

\begin{corollary}\label{cor:failure}
If \(K\) contains no rational of even reduced denominator, then for
any \(\epsilon>0\) there are arbitrarily large \(n\) with a first
rejection at \(n\) of a fraction of reduced denominator \(2p<2^{n^\epsilon}\),
\(p\) prime. Any fixed finite initial decisions can be prescribed.
\end{corollary}
\begin{proof}
Take \(B>\max(1,1/\epsilon)\), extend the prescription to length \(m\),
and apply part~3. The prime number theorem supplies a nonexceptional
prime and \((p-1)2^{-m}\to\infty\). A surviving fraction must eventually
fail at some \(n>N\). Then \(\log_2(2p)\le D+1<n^\epsilon\) for
large \(Q\). This replaces \(2/5+\epsilon\) in Hong's
\cite[Corollary~2]{HongCount} by \(\epsilon\).
\end{proof}

\section{When a test reads a periodic word}\label{sec:collisions}

Let \(D\) now be an integer and let \(20L\le m\le D^\alpha\), with
fixed \(0<\alpha<1\). Given a word of \(D\) bits with integer value
\(j\), write it repeatedly after the binary point. Alternatively,
complement every second block, interchanging zeros and ones. The
resulting values of \(z\) are respectively
\begin{equation}\label{eq:words}
             \frac{j}{2^D-1},\qquad
             \frac{j2^D+2^D-1-j}{2^{2D}-1}
                       =\frac{j+1}{2^D+1}.
\end{equation}
The first coding counts zero twice modulo one, and the second omits
zero. In the first we discard the all-ones word when matching the
grid, keeping the terminating expansion of zero.

We want to use Lemma~\ref{lem:fresh} even for \(y\) far larger than
\(D\). For example, a test using the bits at \(u\) and \(u+D\)
reads the same address twice. This causes no problem if the readings
are in separate branches. In \eqref{eq:rec} we added the probabilities
for the children. We did need the block at their parent to be fresh
given all the blocks used below it.

\subsection{Counting collisions along one branch}

Write \(\|x\|_D=\min_{k\in\Z}|x-kD|\). No site \(v<D/2\) can
violate separation, since all its blocks end before the end of the
word and each descendant block ends before the parent block starts.
Call \(v\ge D/2\) bad if
\begin{equation}\label{eq:bad}
    \|v\|_D\le 2m+2L
       \quad\text{or}\quad
    \|v-w\|_D\le L\quad\text{for some }w\in\calD(v),\ w<v .
\end{equation}
The first condition protects the initial addresses and the second
protects the block at \(v\) from repetition below it. For convenience
we restart at \(v\) with the full allowance \(L\).

\begin{lemma}\label{lem:collision}
In \(V\le v<2V\), \(v\le X\), the number of bad sites is at most
\[
                 V D^{-\gamma+o(1)},\qquad
                 \gamma=\min(1-\alpha,1/10).
\]
Consequently in every band all but \(O(t D^{-\gamma+o(1)})\)
candidate tests are separated.
\end{lemma}
\begin{proof}
We can assume \(V\ge D/4\). The first condition in \eqref{eq:bad}
costs \(O(V(m+L)/D)\) by counting intervals around multiples of \(D\).
For the second condition we count first the cases where one endpoint
or the product of the multipliers is small. Set \(G=\lfloor D^{1/10}\rfloor\).

If \(w\le\sqrt D\), then \(\|v\|_D\le\sqrt D+L\), costing
\(O(V/\sqrt D)\) sites altogether. If the product \(a\) on the path
is in \([2,G)\), \eqref{eq:shift} gives
\(\|(1-1/a)v\|_D\le2L\). For each \(a\) this costs \(O(LV/D)\)
sites, since the slope is at least \(1/2\).

\smallskip
\noindent\emph{Cutting at a large product.}
For the remaining collisions, stop the path the first time its product
\(g\) reaches or exceeds \(G\). Write \(u\) for the site there.
The point of stopping here is that the step which crosses \(G\)
can have an arbitrarily large multiplier, yet its offset is charged
only at the preceding product, which is below \(G\). Thus
\eqref{eq:shift} gives
\begin{equation}\label{eq:cut}
       v=gu-e,\qquad 0\le e\le GL,\qquad
       u\ge w>\sqrt D,\qquad w\in\calD(u).
\end{equation}
In a dyadic range \(U\le u<2U\) this gives
\(G\le g\le3V/U\), \(U>\sqrt D/2\).
For each \(u,w\) we would like the possible \(g\)'s to be well
separated. The only obstruction is a small multiple of \(u\) close
to a multiple of \(D\).

Call \(u\) exceptional if \(\|ku\|_D\le4GL\) for some
\(1\le k\le G\). For each \(k\) there are
\(O((kU/D+1)(GL/k+1))\) such integers in the range. Summing gives
an exceptional fraction \(O(G^2 L(1/D+1/U))\).
For these \(u\), forget \(w\) and allow every \(g,e\) in
\eqref{eq:cut}. There are \(O((V/U)GL)\) choices per \(u\),
costing \(O(VG^3L^2/\sqrt D)\) sites.

For each remaining \(u\), fix \(w\in\calD(u)\).
We need \(\|gu-w\|_D\le 2GL\). Two solutions in \(G\) consecutive
integers would make \(u\) exceptional by subtraction. This leaves
\(O(V/(UG))\) choices for \(g\). For each of these, the conditions
\(v\in[gu-GL,gu]\) and \(\|v-w\|_D\le L\) leave at most \(2L+1\)
integers, since \(GL+2L<D\). By \eqref{eq:meanD} the cost is
\[
       O\left(\frac{VL}{UG}
          \sum_{\substack{U\le u<2U\\u\le X}}|\calD(u)|\right)
                        \le V D^{-1/10+o(1)} .
\]
This use of the number of distinct endpoints is essential to the
estimate. Counting ordered paths here would lose the saving \(1/G\).
Summing over \(O(\log X)\) ranges gives the first assertion.

\smallskip
\noindent\emph{Returning to the test position.}
If \(y\in[1.25t,1.4t]\) reaches a bad site \(v\) by a path with
pair \((a,S)\) from Lemma~\ref{lem:records}, then
\[
        1.25t/a\le v\le1.4t/a+L,\qquad v\ge D/2 .
\]
Hence \(t/a\gg D\), and there are at most
\((t/a)D^{-\gamma+o(1)}\) choices of bad \(v\), by the bound just
proved. For each, \eqref{eq:inverse} allows at most
\((L+1)a\rho\) starts. Summing \eqref{eq:sumrho} gives the asserted
bound on starts. This includes a bad starting site itself, via the
empty path.
\end{proof}

\subsection{Counting on both grids}

\begin{proof}[Proof of Theorem~\ref{thm:grid}]
Take \(m=\lfloor D^\alpha\rfloor\) with \(\alpha>\beta\).
Lemmas~\ref{lem:collision} and \ref{lem:pack} give \(10H\)
separated tests on disjoint addresses in each band. Fix \(P,\theta\)
and \(b=2^D\pm1\). We will prove
\begin{equation}\label{eq:grid}
                \lambda_{b,\theta}(I_P\setminus K_N)
                        \le 2^{-m} X^{-50H}.
\end{equation}

Choose a uniform \(U\) in \([0,1)\) and use its first \(D\) binary
digits as the word in \eqref{eq:words}. The resulting \(z\) differs
from \(U\) by at most \(2^{-D}\). Apart from an error in probability
of \(O(2^{-D})\) for the one exceptional word or grid point, this
samples the grid modulo one. Membership of \(\theta+z\) in \(I_P\)
is tested on the circle, using the unique lift into \(I_P\) when
available. Replacing \(z\) by \(U\) in \emph{this membership test}
costs \(O(2^{-D})\) by the two endpoints. We still evaluate
\eqref{eq:state} on the actual repeated or complemented word.
Replacing its deep bits by the bits of \(U\) would be unjustified.

For this probability bound we sample all words, charging the exceptional
case to the error above. Conditional only on \(U\in I_P-\theta\)
modulo one, the bits after \(m\) are independent and fair. Thus
\eqref{eq:rare} holds for the tests
on the word. Since every first failure forces all tests in its band
to return \(\err\), the left side of \eqref{eq:grid} is at most
\(O(2^{-D})+2^{-m}X^{-100H}\). This proves \eqref{eq:grid} since
\(m+H\log X=o(D)\).

Put \(d=\gcd(b,q)\). A translated \(d\)-grid is contained in a
translated \(b\)-grid, so the normalized failure bound costs at most
a factor \(b/d\le2^H\). A translated \(q\)-grid is a disjoint union
of \(q/d\) translates of a \(d\)-grid. Its normalized bound has
the same cost. For \(q\le2^{4N}\) the further factor \(q/\varphi(q)\)
is at most \(1+4N\). The interval error \(O((1+\log q)/\sqrt q)\)
is negligible since \(q\ge b\,2^{-H}\). Comparing \(I_P\) and \(J_P\)
as in Theorem~\ref{thm:main} proves \eqref{eq:local}.

For \(q>2^{4N}\) simply count the \(2^{n-m}\) subintervals of depth
\(n\) in \(J_P\). Their total length is
\(2^{-m}(1+O(2^{-n}))\), and the normalized counting error is
\(O(2^N(1+\log q)/\sqrt q)=o(2^{-m-H})\).
\end{proof}

\newpage
\section{One sparse numerator and many free digits}\label{sec:free}

In the example following Theorem~\ref{thm:runs}, take the \(128\) centers
\(a=155649+2s\) for \(0\le s<128\).
The seven bits just above the units bit are free. Every odd numerator
within \(32\) of any center gives the initial decisions take, skip, take
on both grids and passes through step \(256\). The center \(155649\)
shares a factor of three with \(131070\), whereas \(155651\) is coprime
to both denominators. Choosing just one bit can put both central
fractions in lowest terms.

What makes the initial decisions agree? They specify a short interval
of target values. We place the whole run well inside that interval
by fixing the leading bits of the center. Only then do we choose
bits to guard against later failures.

\begin{proof}[Proof of Theorem~\ref{thm:runs}]
\emph{How many leading bits to protect.}
We need \(10h_0\) disjoint tests per band. Taking \(m=\lfloor D^\alpha\rfloor\)
as in Theorem~\ref{thm:grid} supplies enough, but would waste many
leading bits when \(r\) and \(h_0\) are small.

There is a common \(F(D)\ge1\) of size \(D^{o(1)}\) such that for
every \(20L\le m\le D^\alpha\) each band admits at least \(m/F(D)\)
tests as in Lemma~\ref{lem:pack}, each using at most \(F(D)\) addresses.
Indeed, use the collection in Lemma~\ref{lem:records} for \(m=20L\).
Raising \(m\) only removes paths, so \eqref{eq:meanD} and \eqref{eq:inverse}
hold with the same losses. In \eqref{eq:load} we still use the actual
cutoff \(a\le 1.4t/(m-L)\). Lemma~\ref{lem:weight} is uniform in \(m\),
and in Lemma~\ref{lem:collision} the first collision bound uses only
\(m\le D^\alpha\). The remaining estimates there use the same collection.
Thus the size bounds and the selection in Lemma~\ref{lem:pack} hold
uniformly.

Take
\[
             m=\max\{r,20L,\lceil 10h_0 F(D)\rceil\}.
\]
Since \(\beta<\alpha\), we have \(m\le D^\alpha\) for large \(D\)
and \(m-r\le h_0D^{o(1)}\). Extend the prescribed decisions to length
\(m\) by skips and let \(P\) be their sum.

\smallskip
\noindent\emph{Placing the run.}
Put \(T=2^{-m}\) and \(U=2^D\). For an integer \(J\) we want
\[
       a=2J+1,\qquad
       \frac{J+h+1/2}{U\pm1}\in I_P=[P,P+T).
\]
It suffices to place \(J/U\) in the middle three quarters of \(I_P\).
Indeed \(0\le J/U<2\) there, and
\[
     \left|\frac{J+h+1/2}{U\pm1}-\frac JU\right|
      \le\frac{2^{h_0}+5/2}{U-1}<T/8
\]
for large \(D\), since \(m+h_0=o(D)\).

Inside \([P+T/8,P+7T/8]\) choose a half-open interval of length
\(T/4\) starting at a multiple of \(T/4\). There are at least two
choices, so we can avoid one ending at \(1\). No such interval straddles
\(1\). Write \(J=cU+j\), with \(c\in\{0,1\}\) and \(0\le j<U\).
Requiring \(J/U\) to lie in this interval fixes \(c\) and exactly
the first \(m+2\) bits of the \(D\)-bit word \(j\). It excludes
\(j=U-1\), since \(P+T\le E<2\) and the interval does not end at
\(1\) or \(2\). For \(P=0\) take \([T/4,T/2)\), giving \(a<U-1\).

In the numerical example \(P=1+1/7\) and \(m=3\). The interval
\([38/32,39/32)\) works. Here \(J=38\cdot 2048+s\) for the indicated
centers, so \(c=1\). This illustrates the placement alone. The finite
survival check is separate.

\smallskip
\noindent\emph{Using one word for all the targets.}
Write each target as \(c+z+\theta\), using the two readings of \(j\)
in \eqref{eq:words}. The leading bit \(c\) changes the phase since
\(U\) differs from the denominator of \(z\) by one.
\[
\begin{array}{c|cc}
 b & z & \theta\\ \hline
 U-1 & j/b & (h+1/2+c)/b\\
 U+1 & (j+1)/b & (h-1/2-c)/b
\end{array}
\]
Each phase is fixed before choosing the remaining bits. Neither the
phase nor complementing alternate blocks changes which addresses a
test reads. Use the same \(k=10h_0\) disjoint tests in each band for
all signs and shifts.

Choose the remaining bits independently and fairly.
Each test is undecided with probability at most \(4X^{-40}\).
Indeed it avoids the first \(m\) addresses, so prescribing the next
two can cost at most a factor of four. Tests within a band remain
independent since they use disjoint addresses. For a given sign,
shift and band the probability of at least \(k/2\) undecided tests
is at most
\[
                       2^k(4X^{-40})^{k/2}.
\]
The sum over \(O(2^{h_0}\log X)\) choices tends to zero uniformly
in \(h_0\ge1\). Choose an assignment for which every requirement
has more than \(k/2\) definite answers.

Protect the first \(m+3\) bits of \(a\), namely \(c\) and the first
\(m+2\) bits of \(j\), and its final one. Among the intervening bits
mark those queried by the tests. This marks at most
\(O(kF(D)\log X)=h_0D^{o(1)}\) positions. Filling the unmarked
intervening bits arbitrarily leaves all answers unchanged. Changing
up to \(h_0\) marked bits can affect at most \(h_0\) tests per band.
Each sign and shift therefore retains a definite answer in every band.
The protected bits keep all targets in \(I_P\), and
Lemma~\ref{lem:detect} rules out a later first failure through \(N\).
Counting even the leading bits and the final one, we have prescribed
at most \(m+4+O(kF(D)\log X)\le r+h_0D^{o(1)}\) bits.

\smallskip
\noindent\emph{Choosing a sparse coprime center.}
To impose
coprimality we use a consecutive interval of
\(R=\lceil1000(\log_2(2D))^2\rceil\) free bits. There is room for
such an interval since the marked positions split the last
\(D-m-2\) bits of \(j\) into at most \(1+D^{\beta+o(1)}\) free runs.
Set all other free bits to zero. As the \(R\) bits vary, \(a\)
runs through \(2^R\) terms of an arithmetic progression with step
a power of two. For each odd integer \(d\) the proportion divisible
by \(d\) differs from \(1/d\) by at most \(2^{-R}\).

Put \(M=2^{2D}-1\) and take an odd integer \(l\) between \(40\log(2D)\)
and \(40\log(2D)+2\). Truncating inclusion--exclusion on the primes
dividing \(M\) after \(l\) factors gives a lower bound for the
proportion coprime to \(M\). There are at most \(2D\) such primes.
Replacing the divisibility proportions by reciprocal products costs
at most \((2D+1)^{l+1}2^{-R}=o(D^{-2})\). The resulting lower sum
is within
\[
       \frac{(\sum_{p\mid M}1/p)^{l+1}}{(l+1)!}
            \le \left(\frac{\e\log(2D+1)}{l+1}\right)^{l+1}
            =o(D^{-2})
\]
of \(\prod_{p\mid M}(1-1/p)\), by the next inclusion--exclusion
bound for independent events. Here and below \(p\) denotes a prime.
The \(i\)-th prime in increasing order is at least \(i+1\), giving
both the harmonic sum bound and a product at least \(1/(2D+1)\).
A coprime choice exists. The prescribed bits contribute at most
\(r+h_0D^{o(1)}\) ones and the free interval adds at most
\(R=D^{o(1)}\), as required.
\end{proof}

The freedom to change marked bits also lets us rule out shorter
periods, even when \(D\) is composite.

\begin{corollary}\label{cor:free}
For every sufficiently large \(D\), one can prescribe \(D^{o(1)}\)
bits of a word \(w\) of length \(D\) so that every completion gives
a target \(0.0\overline w\) of least eventual period \(D\) and even
reduced denominator in \(K_N\).
\end{corollary}
\begin{proof}
Take \(r=0\) and \(h_0=\lceil\log_2 D\rceil\) in
Theorem~\ref{thm:runs}. Use the minus sign with \(h=0\).
The two leading bits of \(a\) are zero. Its last \(D\) bits form a
word \(w\) with \(0.0\overline w=a/(2(2^D-1))\) and final bit one.

For each prime \(p\mid D\) set bit \(D-D/p\) of \(w\) to zero.
These positions are at least \(D/2\), beyond the \(D^{o(1)}\) protected
leading bits for large \(D\). They require at most \(h_0\) changes
even if all are marked, since \(D\) has at most \(\log_2 D\) distinct
prime factors. Fix these bits as well as the protected and remaining
marked bits. Every completion still works. The final one rules out
period \(D/p\) for each \(p\mid D\), and every proper divisor of \(D\)
divides some \(D/p\). Thus the least period is \(D\).
\end{proof}
\newpage
\section{What a long run cannot tell us}\label{sec:limit}

Increasing \(B\) always leaves open the possibility of a much later
first failure. There is a more concrete reason for caution. Hong
\cite[Theorem~8]{HongCount} showed that his finite counts persist for
nearby sequences of weights with opposite answers to the infinite
question. We adapt his argument to preserve all the polynomial
depths at once.

\begin{proposition}\label{prop:limit}
Theorems~\ref{thm:main}--\ref{thm:runs} hold for any weights
\[
       w_i'=w_i+\delta_i,\qquad |\delta_i|\le b_i=2^{-2^i-10},
\]
using the corresponding prefix sums, tails and subsum intervals.
Even if every weight is required to be rational of odd denominator
and the first \(2^{61}\) weights are unchanged, one can arrange
either of the following outcomes.
\begin{enumerate}
\item Every infinite subsum is irrational.
\item The sum of the whole series has even reduced denominator.
\end{enumerate}
In both examples Proposition~\ref{prop:finite} still holds.
\end{proposition}
\begin{proof}
The inequalities \(2^i\ge2i\) and \(\sum_{j\ge i}b_j\le2b_i\)
preserve positivity and the strict gaps by \eqref{eq:tail}.
The term \(4^{-i}/3\) in \(T_i\) gives \(T_i'>2^{-i}\), and
\(T_i'=2^{-i}+O(4^{-i})\). Use the exact new prefix \(P'\) in the
test. Beyond the prefix use the old geometric expansions, allowing
for their total error. At every reading this costs at most
\[
                 2^X\sum_{i>m} b_i\le 2^{X+1} b_{m+1}
                         =o(2^{-L})
\]
since \(m\ge20L\). The new excess at a first failure is at most
\(3\cdot4^{-n}\). These bounds still fit inside \(8X2^{-s}\) in
Lemma~\ref{lem:detect}. All subsequent address and counting estimates
apply unchanged. In Section~\ref{sec:free} we still have
\(P'+2^{-m}\le\sum_i w'_i<2\). The choice of interval there avoids
an endpoint at \(1\) even if a perturbed prefix interval crosses \(1\).
The limiting proportion is now \(1/\sum_i w'_i\).
If the first \(2^{61}\) weights are unchanged, Lemma~\ref{lem:hong}
still applies to failures through \(2^{60}\), since the selected
terms are unchanged and \(T_n'>2^{-n}\).

To obtain the first outcome, enumerate the rationals and fix longer
and longer initial segments of the weights. For each rational \(x\),
leave the unfixed weights provisionally at their original values.
If \(x\) is outside the current subsum set, its distance from that
compact set is positive. Fix enough weights that the total remaining
latitude is smaller than this distance. If \(x\) is a finite subsum,
fix through its last term. Strict gaps preserve uniqueness.

Otherwise choose an unfixed index used by the infinite representation
of \(x\). The subsums using this index form a compact nowhere dense
set, and the compact set omitting it misses \(x\). Varying this one
weight translates the first set and leaves the second fixed. Hence
an open interval of arbitrarily small adjustments excludes \(x\).
Take one of odd denominator within the allowance and fix enough
further weights to preserve the exclusion. Advance the fixed segment
by at least one at every stage. No rational can then have an infinite
representation in the limit.

For the second outcome let \(f=2^{61}\). Choose a rational of even
reduced denominator within \(b_{f+1}/2\) of \(E\). Starting with
\(i=f+1\), if the remaining difference has absolute value at most
\(b_i/2\), choose a rational adjustment \(\delta_i\) of odd denominator
within \(b_{i+1}/2\) of that difference. Such rationals are dense.
The adjustments stay within their allowances and the difference
tends to zero.
\end{proof}

\newpage
\section*{Verification}
Run \texttt{python3 -I checks/check.py} from the extracted verification
archive or the
\href{https://github.com/twinheterodox/lambert-series-and-recurrences/tree/main/mersenne-greedy-survival}{paper directory}.
This verifies the certificate in Section~\ref{sec:finite}. The general
theorems require no computation.

For \(D=16\) the program verifies 256 decisions for each of the
160 numerators in Section~\ref{sec:free} and 130 further numerators
on both grids. Each remainder must lie in \([0,2^{-i}]\).
For all 510 prefixes of lengths one through eight it checks placement
and both phases at the extreme words and shifts. It also tests
\eqref{eq:state} on 96 known gaps at reduced precision.

An independent AI audit on 26 December 2026 checked the mathematics
and exposition of the 16-page first draft and reproduced its finite
calculations. The prescribed decisions in Theorem~\ref{thm:runs}
and the corresponding example are new in this revision.

\end{document}